\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Modular tensor crossings with intermediate observations},pdfauthor={Yan Ru Pei},pdfkeywords={arithmetic tensor geometry, flattening rank, reflected entropy, information density, Markov chains}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\op}[1]{\lVert #1\rVert_{\mathrm{op}}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\openpre}[2]{\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/#1/paper.pdf}{#2}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\title{\bfseries Modular tensor crossings\\with intermediate observations}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\\[3pt]\small\href{https://doi.org/10.5281/zenodo.25480226}{https://doi.org/10.5281/zenodo.25480226}}
\begin{document}
\maketitle
\begin{abstract}
We study two copies of a probability tensor with two distinguished endpoints. Each summand in an approximation has bounded matrix rank across a cut separating both endpoint pairs. Different summands may place the intermediate observations on different sides of the cut. The sum lies on a dyadic grid and allows entrywise corrections by multiples of a power of two. Assuming the flat crossing bounds from arithmetic tensor geometry, we determine the width exponents for independent repetitions under both precision conditions of Theorem~\ref{thm:minimum}. The common exponent is $\sqrt 2$ times the least entropy of the squared singular values of the unit tensor over separating cuts. Independent random signs on whole words reduce all the cuts at once to the two endpoint pairings. We also bound the error for a single growing experiment by a tail of the endpoint information density. For square-root probability amplitudes with a binary endpoint, deleting all intermediate observations minimizes the rate. On a free homogeneous zero-field Ising chain with $0<c<1$ the full rate stays constant with length while the endpoint rate tends to zero.
\end{abstract}

\section{Which observations must the approximation retain?}

Consider a free zero-field Ising chain of $m$ edges with adjacent spin correlation $0<c<1$. The two end spins have correlation $c^m$. Suppose we keep the whole path in the array we want to represent. In the crossing problem below, even if each summand can choose its own cut through the path, the cost per independent sample is the same as for a single edge. If we first sum out the interior spins, the cost decays to zero. The two rates are
\[
  f(c) \quad\text{and}\quad f(c^m),\qquad
  f(u)=\sqrt 2\,h_2\left(\frac{1+\sqrt{1-u^2}}2\right),
\]
where $h_2$ is binary entropy. These formulas use the square-root amplitudes defined below, the flat crossing hypothesis and both precision conditions of Theorem~\ref{thm:minimum}. We take the copy limit at fixed $m$.

\subsection{The approximation problem}

All alphabets are finite and all logarithms are binary unless indicated otherwise. A leg is one index of a real array. A cut partitions the legs into two sets and gives a matrix by grouping the indices on each side. We use the Frobenius norm $\F{\cdot}$ and the matrix operator norm $\op{\cdot}$.

Let $A$ be a nonnegative array of entry sum one, with distinguished legs $x,y$ and any fixed number of intermediate legs. Put
\begin{equation}\label{eq:cut}
 \Psi=\frac{A}{\F A},\qquad
 s=\min_{C\ \mathrm{separating}\ x,y}
 H\big((\sigma_j(\Psi_C)^2)_j\big).
\end{equation}
Here $\Psi_C$ is the matrix of the cut, $\sigma_j$ its singular values, and $H(p)=-\sum_j p_j\log p_j$ with $0\log 0=0$. The list in \eqref{eq:cut} has sum one. For observations of law $P$ we will often take
\begin{equation}\label{eq:physical}
 A=A(P)=\frac{\sqrt P}{\sum_z\sqrt{P(z)}},\qquad \Psi=\sqrt P ,
\end{equation}
with entrywise square root and $z$ ranging over all configurations. This fixes the normalization before taking powers. The arithmetic constraints below make the scale of the target relevant even for relative error.

In $A^{\otimes n}$ group the $n$ copies of each leg into one word. Call this array a wire and consider the target
\[
 Y_n=A^{\otimes n}\otimes A^{\otimes n}.
\]
Write the endpoints as $x,y$ on the first wire and $x',y'$ on the second. A branch of width $w$ is a real array of rank at most $w$ across some cut inducing one of
\begin{equation}\label{eq:orient}
 xx'\mid yy'\qquad\text{or}\qquad xy'\mid yx'
\end{equation}
on the endpoints. Each intermediate word may be placed on either side, independently for every branch. Let $X$ be a finite sum of branches. Denote by $m_n,v_n\ge 1$ the respective budgets for the \emph{sums} of their widths in the two orientations. We allow an empty sum. Rates $\rho,\tau\ge 0$ mean
\begin{equation}\label{eq:rates}
 \log m_n\le n\rho+o(n),\qquad
 \log v_n\le n\tau+o(n).
\end{equation}
For integers $b=b_n\ge 0$, $q=q_n\ge 1$ allow decoded arrays
\begin{equation}\label{eq:grids}
 T=X+G,\qquad X\in 2^{-b}\Z,\quad G\in 2^q\Z
 \quad\text{entrywise}.
\end{equation}
The first grid constrains only the raw sum $X$. The individual branches may be arbitrarily large and may cancel. The correction $G$ has no rank constraint. Write $E_n$ for the infimum of $\F{Y_n-T}/\F{Y_n}$ at the given budgets and precision.

\begin{theorem}[Minimum over separating cuts]\label{thm:minimum}
Assume Hypothesis~\ref{hyp:flat}. For every fixed $A$ as above the following statements hold.
\begin{enumerate}
\item If \eqref{eq:rates} holds, $\rho^2+\tau^2<4s^2$ and
\begin{equation}\label{eq:precision}
 \log(1+b/q)=o(n),
\end{equation}
then $E_n\to 1$.
\item For each nonnegative pair with $\rho^2+\tau^2=4s^2$ there are budgets satisfying \eqref{eq:rates} and approximations with $G=0$ and relative error tending to zero whenever $b\ge C_A n$ for a sufficiently large constant $C_A$.
\end{enumerate}
Consequently, if both precision conditions hold and $0<\epsilon<1$ is fixed, the least common positive integer budget $w_n$ allowing relative error at most $\epsilon$ exists for all sufficiently large $n$ and satisfies
\[
 \lim_{n\to\infty}\frac{\log w_n}{n}=\sqrt 2\,s .
\]
\end{theorem}

The construction allows sublinear slack in both log widths. It gives no assertion for prescribed exact caps on the circle. Sufficient fractional precision matters even when \eqref{eq:precision} holds. At $b=0$ every decoded entry is integral. When $s>0$, $\max A<1$, so eventually every target entry is less than $1/2$ and zero is optimal at any widths.

\subsection{The flat input and the reduction}

For $D\ge 1$ define the pair of identity wires
\[
 J_D(i,j,k,l)=\ind_{\{i=k\}}\ind_{\{j=l\}},
 \qquad i,j,k,l\in\{1,\ldots,D\}.
\]
Its Frobenius norm is $D$. We use the following equal-side case of the flat rectangle result in \cite[Proposition~1]{companion}.

\begin{hypothesis}[Flat crossing]\label{hyp:flat}
Let $\log D=na+o(n)$ with $a>0$. Use \eqref{eq:rates} and \eqref{eq:grids} with $X$ the sum of two real arrays of ranks at most $m_n,v_n$ on $ij\mid kl$ and $il\mid jk$, respectively.
\begin{enumerate}
\item Under \eqref{eq:precision}, if $\rho^2+\tau^2<4a^2$, the infimum of $\F{J_D-T}/D$ tends to one.
\item If $\rho^2+\tau^2=4a^2$, there are budgets as in \eqref{eq:rates} and exact integral scores $X=J_D$, with $G=0$.
\end{enumerate}
\end{hypothesis}

Indeed, in the notation of \cite[Proposition~1]{companion}, the two alphabet rates are both $a$. The strict quadratic inequality already gives $\max(\rho,\tau)<2a$. The infimum in the first part gives a bound uniform over all scores at the chosen budgets, which will matter for random restrictions.

The converse in that proposition uses the planar price bounds of OpenAI \cite[Eq.~(2.3), \S4.2 and Theorem~5.3]{geo} and Feng's amplification at fixed modulus \cite[Lemma~14.3b, Eq.~(14.7) and Corollary~14.4]{feng}. The latter argument invokes the modular comparison in \cite[Theorems~5.8 and~8.1]{atg}. For two straight wires meeting at the center of a rectangle, gathering all indices there has the same price as the wires. This equality permits amplification of the norm error while the modulus stays fixed. The construction on the open arc uses the integral shifted crossing of \cite[Theorem~4.1]{geo}. At either end one may simply enumerate the $D^2$ matches in a single orientation. We take the stated flat conclusions as inputs throughout.

For two matrices the companion paper \cite[Theorem~2 and its proof]{companion} treats general singular spectra and uses randomized rounding of singular projections. Here even the grouping of the intermediate observations can change from summand to summand. Choosing a minimizing cut suffices for the upper bound, but a projection acting jointly on that cut can destroy the rank bound on another branch. We contract each intermediate word separately against independent signs. Every branch then factors across one of the two cuts in Hypothesis~\ref{hyp:flat}. Section~\ref{sec:signs} controls the entire squared singular mass of the contracted target. Section~\ref{sec:rateproof} implements the remaining projections with integer maps. Section~\ref{sec:tail} uses sampling in place of spectral concentration to handle a single experiment with a growing number of legs. Section~\ref{sec:binary} compares full arrays with their endpoint marginals.

\section{Reducing all cuts by random signs}\label{sec:signs}

Viewed as a pure state, $\Psi$ has entanglement entropy $H((\sigma_j(\Psi_C)^2)_j)$ on cut $C$. The minimum in \eqref{eq:cut} already appears in the asymptotic entanglement of assistance of Horodecki, Oppenheim and Winter \cite[\S VII, Eq.~(57) and the discussion following it]{how}. Their task is to extract entanglement between two parties with the help of the others. Here we need a reduction that preserves both grids for an arbitrary proposed approximation and controls its error along with the target. Vrana \cite[Proposition 3.2 and p.~29]{vr} uses independent signs in an eigenbasis and discusses successive contractions for multiple cuts. Colomer and Winter \cite[Section 6.2]{cw} treat separate smoothing of cuts with local random unitaries. We use signs in the original integer coordinates. We truncate different cuts separately in the analysis, while the actual contraction must work for all branches at once.

Contracting a leg amounts to summing its slices against a vector of coefficients. For each leg we use an independent vector of independent fair signs, one sign for each value of the entire leg. For a word this means one sign for each possible word. Given a fixed array $U$, let $U_j$ denote the result after contracting $j$ designated legs. Then
\begin{equation}\label{eq:moments}
 \E\F{U_j}^2=\F U^2,\qquad
 \E\F{U_j}^4\le 3^j\F U^4 .
\end{equation}
For one contraction, an output entry $\sum_h\epsilon_h u_h$ has second moment $\sum_h u_h^2$ and fourth moment $3(\sum_h u_h^2)^2-2\sum_h u_h^4$. Apply Cauchy--Schwarz to each pair of squared output entries and sum. Conditioning on the previous contractions proves \eqref{eq:moments}. Each map is integral. On any cut, contracting a leg acts on just one side, so the rank across the induced cut cannot increase.

\begin{lemma}[Spectrum after contraction]\label{lem:spectrum}
Apply these contractions to all intermediate words of $\Psi^{\otimes N}$ and let $W$ be the resulting endpoint matrix. For every $\delta>0$,
\begin{equation}\label{eq:band}
 \E\sum_{j:\ \sigma_j(W)^2\notin I_N(\delta)}\sigma_j(W)^2\longrightarrow 0,
 \qquad
 I_N(\delta)=[2^{-N(s+\delta)},2^{-N(s-\delta)}].
\end{equation}
The matrix $W$ in this formula has no further normalization.
\end{lemma}

\begin{proof}
On each original cut, sample a positive squared singular value of the tensor power with probability equal to that value. The negative logarithm of the sample is a sum of $N$ independent copies of a finite random variable of mean the cut entropy. We use the law of large numbers on the minimizing cut for the small singular values and on every separating cut for the large ones.

\paragraph{Small values.}
On a minimizing cut keep only squared singular values at least $2^{-N(s+\delta/2)}$. The resulting array differs in squared norm by $o(1)$ and has rank at most $R=\lfloor 2^{N(s+\delta/2)}\rfloor$ on this cut. After the same contractions it still has rank at most $R$ and the expected squared error is unchanged. By best rank-$R$ approximation, the expected mass past the first $R$ squared singular values of $W$ is $o(1)$. Among the first $R$, values below the band contribute at most $R2^{-N(s+\delta)}$.

\paragraph{Large values.}
At each stage we show that on every remaining separating cut, for every $r'<s$, the expected mass of squared singular values above $2^{-Nr'}$ tends to zero. This holds initially by the law of large numbers. For the induction step take $r'<r<s$, call the next leg $H$, and fix a surviving cut $U\mid V$. Let $T$ be the current tensor before contracting $H$.

On $U\mid HV$ project off the left singular vectors with squared values above $2^{-Nr}$. On $UH\mid V$ project off the corresponding right singular vectors at the same threshold. These two projections act on disjoint sets of legs. Their product gives $T'$ with $\E\F{T-T'}^2=o(1)$ since the squared loss is at most the sum of the two discarded masses. Each old matrix of $T'$ has operator norm at most $2^{-Nr/2}$, as the other projection acts on its opposite side.

Write $M_h$ for the slices of $T'$ on $H$. With the same fresh signs contract $T'$ to $Z=\sum_h\epsilon_h M_h$ and $T$ to $W_0$. Put
\[
 L=\sum_h M_hM_h^\top,\qquad R_0=\sum_h M_h^\top M_h .
\]
Both matrices have operator norm at most $2^{-Nr}$ and trace $\F{T'}^2$. Expanding the fourth moment gives
\begin{align*}
 \E_\epsilon\tr[(ZZ^\top)^2]
 &=\tr(L^2)+\tr(R_0^2)+
    \sum_{i,j}\tr[(M_iM_j^\top)^2]
     -2\sum_i\tr[(M_iM_i^\top)^2]\\
 &\le 3\cdot 2^{-Nr}\F T^2.
\end{align*}
Indeed $\tr(B^2)\le\F B^2$ and $\sum_{i,j}\F{M_iM_j^\top}^2=\tr(R_0^2)$. The last term corrects the count for four equal indices.

Let $P_0$ project onto the left singular vectors of $W_0$ with squared values above $2^{-Nr'}$. Its rank is at most $2^{Nr'}\F{W_0}^2$. Thus
\[
 \F{P_0W_0}^2
 \le 2\F{W_0-Z}^2+
 2\sqrt{2^{Nr'}\F{W_0}^2\tr[(ZZ^\top)^2]},
\]
by applying Cauchy--Schwarz to $\tr(P_0ZZ^\top)$. Taking expectations, \eqref{eq:moments} bounds the first term by $2\E\F{T-T'}^2$ and Cauchy--Schwarz bounds the second by $2\sqrt 3\,2^{-N(r-r')/2}$. This proves the induction. The number of legs is fixed. Taking $r'=s-\delta$ at the last stage gives \eqref{eq:band}. All projections here were estimates on the target only.
\end{proof}

\section{Preserving the grids}\label{sec:rateproof}

\subsection{Converse in Theorem~\ref{thm:minimum}}

Suppose along a subsequence we have decoded arrays with relative error at most $\epsilon<1$ in the strict lower region. Then $s>0$ and $a_*=\max A<1$. Choose $0<\lambda<1$ so small that
\begin{equation}\label{eq:slack}
 \rho^2+\tau^2<4(1-\lambda)^2s^2 .
\end{equation}
We reserve $\ell=\lfloor\lambda n\rfloor$ samples to ensure that integer projections leave small enough diagonal entries to rescale at the end.

\paragraph{Restriction and selection of signs.}
Fix all legs of the first $\ell$ samples on both wires. Among the slices with nonzero target, some slice has relative error at most $\epsilon$, by summing squared errors. This restriction acts separately on each word. With $N=n-\ell$, the two target factors now have the form
\[
 a_i\F A^N\Psi^{\otimes N},\qquad 0<a_i\le a_*^\ell,\qquad i=1,2 .
\]
Use independent sign contractions on the two wires, applying the same maps to the target and the decoded array. They preserve \eqref{eq:grids}. By rank subadditivity all branches of each orientation now combine into one matrix of rank at most its budget. Denote the contracted decoded array by $T_c$ and the contracted target by
\[
 Y_c=a_1a_2\F A^{2N}\,W_1\otimes W_2 ,
\]
where $W_1,W_2$ are independent matrices as in Lemma~\ref{lem:spectrum}.

Set $u_i=\F{W_i}^2$. By \eqref{eq:moments}, $u_1u_2$ is a probability density with respect to the sign law. Under the law with this density the expected squared relative error is at most $\epsilon^2$. Indeed the density cancels the random denominator on positive-norm outcomes, leaving at most the unweighted expected squared error divided by the squared norm of the sliced target. For either wire the probability under this law of $u_i\notin[1/N,N]$ is at most $(1+3^j)/N$, where $j$ is the fixed number of intermediate legs per wire.

By \eqref{eq:band} choose $\delta_N\downarrow0$ sufficiently slowly that the expected mass outside $I_N(\delta_N)$ still tends to zero. Under the new law the expected \emph{fraction} of mass outside this band equals that original expectation. Thus both fractions are $o(1)$ with probability tending to one, by Markov's inequality with a threshold tending sufficiently slowly to zero. Fix $\epsilon<\epsilon'<1$. The probability of relative error above $\epsilon'$ is at most $(\epsilon/\epsilon')^2$. We can therefore fix signs with both norm bounds, both tail bounds and relative error at most $\epsilon'$.

\paragraph{Integer projections.}
On wire $i$ keep the $r_i$ labels in the band. Their squared mass lies between $(1-o(1))/N$ and $N$, so
\[
 (1-o(1))N^{-1}2^{N(s-\delta_N)}
 \le r_i\le N2^{N(s+\delta_N)},\qquad \log r_i=Ns+o(n).
\]
Let $U_1,\ldots,U_4$ be the coordinate maps onto the corresponding left and right singular vectors, with orthonormal rows. Their product map $\mathcal U=\bigotimes_j U_j$ takes $Y_c$ to a pair of diagonal matrices in tensor product, retaining $1-o(1)$ of its squared norm.

We use the rounding argument of \cite[\S3]{companion}. For either map on wire $i$, put $d_i=\lceil n\sqrt{r_i}\rceil$. Round each entry of $d_iU_j$ independently to the two neighboring integers with probabilities preserving its mean, independently also across maps. Call the resulting integer matrix $d_iB_j$. For analysis only, divide by $d_i$. Then
\[
 \E B_j=U_j,\qquad
 \E(B_j^\top B_j)\preceq U_j^\top U_j+\frac1{4n^2}I .
\]
The extra Gram term is diagonal with entries at most $r_i/(4d_i^2)$. Independence and subtraction of the squared mean give
\begin{equation}\label{eq:variance}
 \E\F{(\bigotimes_j B_j-\mathcal U)T_c}^2
 \le \big[(1+1/(4n^2))^4-1\big]\F{T_c}^2 .
\end{equation}
Indeed in the tensor product of the four Gram bounds the term with no identity correction cancels, and the other terms use $\op{U_j}\le1$. Since $\F{T_c}\le 2\F{Y_c}$, some outcome gives perturbation $o(\F{Y_c})$. We apply the \emph{integer} maps $d_iB_j$ to the decoded array. By \eqref{eq:variance} and contractivity of $\mathcal U$, the result has relative error at most $\epsilon'+o(1)$ against
\[
 d_1^2d_2^2\,\mathcal U Y_c .
\]
Only the norm of the combined decoded array entered the rounding estimate.

\paragraph{Extracting two identity matrices.}
On a minimizing cut let $\sigma_j$ now be the positive singular values of $\Psi_C$. Jensen's inequality and the nuclear norm triangle inequality give
\[
 s=2\sum_j\sigma_j^2\log(1/\sigma_j)
 \le 2\log\sum_j\sigma_j
 \le 2\log\sum_z|\Psi(z)|
 =-2\log\F A .
\]
The second inequality follows by decomposing the matrix into individual entries. Hence on a retained diagonal label of wire $i$ the scaled target factor is bounded by
\[
 d_i^2 a_i\F A^N\sigma_j(W_i)
 \le 2^{Ns+o(n)}a_*^\ell 2^{-Ns/2}2^{-N(s-\delta_N)/2}
 = a_*^\ell 2^{o(n)} .
\]
The reserved samples make this exponentially small.

For each wire group the retained singular values into geometric bins of ratio $1+1/n$. There are $O(n^2)$ bins, since the logarithmic range is $N\delta_N$. Discard bins of size below $2^{Ns-N\delta_N-10\log n}$. Their squared mass in $W_i$ is $O(n^{-8})$, negligible even at $u_i=1/N$. In each remaining bin use the same set of labels on the row and column ends. The products of these square blocks are disjoint and contain $1-o(1)$ of the squared projected target norm. By averaging squared errors some pair of bins has relative error at most $\epsilon'+o(1)$.

Write $D_1,D_2$ for the bin sizes. Both have logarithm $Ns+o(n)$. Replacing all matched products by one of them, say $c_n>0$, changes the target by a relative $O(1/n)$ because their ratio is at most $(1+1/n)^2$. We have $c_n\to0$ exponentially. If the sizes differ, restrict the larger to a uniform subset of $D=\min(D_1,D_2)$ labels, with the same subset at both ends. Each matched coordinate survives with probability $D/\max(D_1,D_2)$ and every other coordinate with at most that probability. The squared target norm shrinks by exactly this fraction. Some restriction therefore preserves the relative error bound against $c_nJ_D$.

Finally multiply the restricted decoded array by the integer nearest to $1/c_n$. The relative error against $J_D$ is at most $(1+O(c_n))(\epsilon'+o(1))+O(c_n)$. Every actual operation has preserved both grids and the width bounds. Since $\log D=n(1-\lambda)s+o(n)$, this contradicts Hypothesis~\ref{hyp:flat} by \eqref{eq:slack}. The zero array attains relative error one, proving the first assertion.

\subsection{Construction and common rate}

Choose a minimizing cut. On this cut the squared singular values of $\Psi^{\otimes n}$ concentrate in $I_n(\delta_n)$ for some $\delta_n\downarrow0$, by the same law of large numbers as before. Keep the corresponding $D$ singular labels, where $\log D=ns+o(n)$. Truncating both wires in this way costs $o(1)$ relative error. If $s=0$, the matrix has rank one and we take $D=1$.

For $s>0$ use the exact integral construction in Hypothesis~\ref{hyp:flat} for $J_D$ at the given point of the circle. For $s=0$ use a single branch. Apply the four singular vector maps on the grouped sides of the minimizing cut, absorbing the singular values of $A^{\otimes n}$ into one end of each wire. All four operator norms are at most one. Each branch keeps its rank bound on the corresponding orientation of these groups, which is an allowed placement of the original words.

To see the required precision explicitly, take $C\ge1$ with all grouped dimensions at most $2^{Cn}$ and $\F A\ge 2^{-C}$. Then $D\le 2^{Cn}$. Round each of the four maps to $B=\lceil(4C+3)n\rceil$ fractional bits. Its operator error is at most $2^{Cn-B}$ by the Frobenius bound. Telescoping the four maps on the exact sum $J_D$, of norm $D$, costs $O(2^{2Cn-B})=o(\F A^{2n})$. The resulting sum is on the $4B$-bit grid because $J_D$ is integral. Thus $b\ge 4B$ suffices, with $G=0$.

The symmetric boundary point gives the upper limit on $\log w_n/n$. A subsequence bounded strictly below that rate would contradict the first assertion whenever $s>0$. For $s=0$ use $w_n\ge 1$. This completes the proof of Theorem~\ref{thm:minimum}.

\section{An endpoint bound without independent repetitions}\label{sec:tail}

Let $P=P_n$ be any probability law on finite endpoints $x,y$ and $L=L_n$ finite intermediate legs. The alphabet sizes are unrestricted. Use the unit amplitude $U=\sqrt P$ directly, so the two-wire target $Y=U\otimes U$ has norm one. This normalization differs from \eqref{eq:physical} for the raw target. We now use $n$ only as a scale parameter. The same branch rules \eqref{eq:orient} and budgets \eqref{eq:rates} apply to these legs, with any legs always placed together grouped first.

Let $p$ be the endpoint law and $p_X,p_Y$ its marginals. For fixed $h>0$ put
\begin{equation}\label{eq:likelihood}
 H_n=\{(x,y):p(x,y)>0,\ p(x,y)\ge 2^{nh}p_X(x)p_Y(y)\},
 \qquad \eta_n=p(H_n).
\end{equation}
Thus $\eta_n$ is the probability that the information density of the endpoints is at least $nh$ bits.

\begin{theorem}[Endpoint information]\label{thm:tail}
Assume the converse in Hypothesis~\ref{hyp:flat}. If $L=o(n)$, \eqref{eq:grids} and \eqref{eq:precision} hold, and $\rho^2+\tau^2<4h^2$, then
\begin{equation}\label{eq:taillower}
 \F{Y-T}^2\ge\eta_n^2-o(1).
\end{equation}
\end{theorem}

For a fixed finite experiment repeated independently $n$ times and grouped by leg, the log likelihood ratio is a sum of independent terms of mean $I$, the mutual information in bits of the two endpoint variables. For any $0<h<I$ the law of large numbers gives $\eta_n\to1$. Thus the optimal error tends to one when $\rho^2+\tau^2<4I^2$, by taking $h$ sufficiently close to $I$. This consequence concerns the unit target in this section.

\begin{proof}
Choose $0<a<h$ with $\rho^2+\tau^2<4a^2$, and put $D=\lfloor2^{na}\rfloor$. It suffices to treat $\F{Y-T}\le1$, so $\F T\le2$. Independently contract the intermediate legs on each wire with signs as in Section~\ref{sec:signs}. Write $B_1,B_2$ for the resulting endpoint matrices, $T_c$ for the contracted decoded array and $R_c=B_1\otimes B_2-T_c$. By \eqref{eq:moments},
\[
 \E\F{R_c}^2=\F{Y-T}^2,\qquad \E\F{T_c}^2=\F T^2 .
\]
For either endpoint matrix $B$, applying the same estimates at fixed endpoints gives
\[
 \E B_{xy}^2=p(x,y),\qquad
 \E B_{xy}^4\le3^L p(x,y)^2 .
\]

\paragraph{Sampling matched pairs.}
Set $K=n3^L$ and $M=nK$. Both are $2^{o(n)}$. In each wire set
\[
 S=\{(x,y)\in H_n:0<B_{xy}^2\le Kp(x,y)\},\qquad
 W=\sum_{(x,y)\in S}B_{xy}^2 .
\]
The expected mass lost to the upper cutoff is at most $\sum_{H_n}3^Lp(x,y)/K\le 1/n$. Thus $\eta_n-1/n\le\E W\le 1$. Retain the event $\mathcal E=\{W_1,W_2\ge1/n\}$ and condition on the signs.

Independently in each wire sample $D$ pairs $(x_i,y_i)$ with replacement according to $B_{xy}^2/W$ on $S$. Use a row map selecting $x_i$ with multiplier $l_i$ and a column map selecting $y_i$ with multiplier $r_i$. These integers are nearest to
\begin{equation}\label{eq:multipliers}
 \frac{\sqrt{Mp_Y(y_i)}}{B_{x_i y_i}},\qquad
 \frac{1}{\sqrt{Mp_Y(y_i)}},
\end{equation}
respectively. On $S$, $B_{xy}^2\le Kp_Y(y)$ and $p_Y(y)\le2^{-nh}$, the latter by $p(x,y)\le p_X(x)$. The relative rounding errors are thus at most $\tfrac12\sqrt{K/M}$ and $\tfrac12\sqrt{M2^{-nh}}$. Both tend to zero uniformly. Hence $l_i r_i B_{x_i y_i}=1+o(1)$ even for a negative sampled entry. Once the pairs are chosen each map acts on one leg. The joint choice of multipliers and repetitions of coordinates cause no difficulty for rank or integrality.

\paragraph{Weights of matched and unmatched labels.}
Let $\E_s$ denote conditional expectation over the sampled pairs. For a matched output label $i$, the squared weight on each input $(x,y)$ obeys
\[
 \E_s[l_i^2r_i^2\ind_{\{x_i=x,y_i=y\}}]\le (1+o(1))/W
\]
by cancellation of $B_{xy}^2$ in the sampling probability. For different labels $i\ne j$ the weights factor. We have
\begin{align*}
 \E_s[l_i^2\ind_{\{x_i=x\}}]
 &\le \frac{(1+o(1))M}{W}\sum_{y:(x,y)\in S}p_Y(y)
 \le \frac{(1+o(1))M2^{-nh}}{W},\\
 \E_s[r_j^2\ind_{\{y_j=y\}}]
 &\le \frac{(1+o(1))K}{MW}.
\end{align*}
For the first bound sum \eqref{eq:likelihood} over the eligible columns of a fixed row of positive mass. For the second sum $B_{xy}^2\le Kp(x,y)$ over eligible rows. A zero marginal contributes zero. In particular an unmatched output has expected squared weight at most $(1+o(1))K2^{-nh}/W^2$ per input.

\paragraph{Comparison to the identities.}
Let $\mathcal M$ be the product of the four integer maps. Compare $\mathcal M T_c$ with $J_D$, dividing squared errors by $D^2$. On the $D^2$ coordinates matched in both wires the mapped target differs from one by a uniform $o(1)$. The matched weight bound in both wires gives expected contribution at most
\[
 (1+o(1))\frac{\F{R_c}^2}{W_1W_2}+o(1).
\]
Indeed, for a uniform diagonal error bound $\gamma_n=o(1)$ use $(u+v)^2\le(1+\zeta)u^2+(1+1/\zeta)v^2$ with $\zeta=\gamma_n+1/n$ on the residual and the diagonal error.

On all other coordinates $J_D$ vanishes. Estimate $\mathcal M T_c$ there directly. In wire $i$, summing the unmatched weights over $D(D-1)$ possible labels and dividing by $D$ gives at most
\[
 \frac{1+o(1)}{W_i}\,\frac{DK2^{-nh}}{W_i}.
\]
The matched bound after this normalization is $(1+o(1))/W_i$. By independence between wires, the three cases with at least one mismatch give, after multiplication by $W_1W_2$, a bound $O(z_n+z_n^2)\F{T_c}^2$ with $z_n=nDK2^{-nh}=o(1)$. These estimates apply to arbitrary fixed contracted arrays since each output coordinate selects a single input coordinate with a multiplier.

For every realization the mapped decoded array obeys the flat budgets and both grids. Thus the flat converse gives
\[
 (1-o(1))W_1W_2
 \le W_1W_2\,\E_s\frac{\F{J_D-\mathcal M T_c}^2}{D^2}
 \le (1+o(1))\F{R_c}^2+o(1)\F{T_c}^2+o(1)W_1W_2
\]
on $\mathcal E$. Average with the original sign probabilities and the indicator of $\mathcal E$. Independence and the bound on $\E W$ imply
\[
 (\eta_n-2/n)_+^2\le \E[\ind_{\mathcal E}W_1W_2]\le 1 .
\]
Dropping the indicator on the nonnegative upper bounds and using $\E\F{T_c}^2\le4$ proves \eqref{eq:taillower}.
\end{proof}

\subsection{Ordinary approximation with a norm budget}

If the sum of the branch norms is bounded, a direct test works with any number of intermediate legs. We record the block estimate also for use in the next section. Group the blocks of a matrix $M$ by endpoint indices $x,y$. The matrix $D$ with entries $D_{xy}=\F{M_{xy}}$ satisfies
\begin{equation}\label{eq:block}
 |u^*Mv|\le \sum_{x,y}\|u_x\|_2D_{xy}\|v_y\|_2,\qquad
 \op M\le\op D .
\end{equation}
This follows by Cauchy--Schwarz on each block.

\begin{proposition}\label{prop:ordinary}
Use the unit target of Theorem~\ref{thm:tail}, with arbitrary $L$. Let $T=\sum_j X_j$ be a sum of real branches with budgets \eqref{eq:rates}, with no grid or modular correction. If
\[
 \sum_j\F{X_j}\le 2^{n\kappa+o(n)},\qquad
 \max(\rho,\tau)+2\kappa<2h,
\]
then \eqref{eq:taillower} holds without Hypothesis~\ref{hyp:flat}.
\end{proposition}

\begin{proof}
Let $U_H$ be $U$ restricted to endpoint pairs in $H_n$ and zero elsewhere. On any separating cut, \eqref{eq:block} bounds its operator norm by that of the scalar matrix $\sqrt p\,\ind_{H_n}$. Entrywise,
\[
 0\le\sqrt{p(x,y)}\,\ind_{H_n}(x,y)
 \le 2^{-nh/2}\frac{p(x,y)}{\sqrt{p_X(x)p_Y(y)}},
\]
where we set the fraction to zero at zero marginals. The normalized joint matrix on the right has norm one before the scalar factor, by Cauchy--Schwarz under $p$ with equality on the square roots of the two marginals. Entrywise domination of nonnegative matrices implies operator norm domination by testing on absolute values.

The test $V=U_H\otimes U_H$ therefore has operator norm at most $2^{-nh}$ on every branch cut, using a transpose for the second orientation. Each branch has nuclear norm on its own cut at most its Frobenius norm times the square root of its width. Thus
\[
 |\langle V,T\rangle|\le 2^{-nh}\sqrt{\max(m_n,v_n)}\sum_j\F{X_j}=o(1).
\]
Restricting the squared error to $H_n$ in both wires and expanding there gives at least $\F V^2-2\langle V,T\rangle=\eta_n^2-o(1)$.
\end{proof}

\section{Marginalizing intermediate observations}\label{sec:binary}

Return to \eqref{eq:physical}. For a fixed finite law $P$ let $s(P)$ denote \eqref{eq:cut} for $\Psi=\sqrt P$. Thus the common rate for $A(P)$ is $\sqrt 2\,s(P)$ under the assumptions of Theorem~\ref{thm:minimum}. For each deletion of intermediate observations we first marginalize $P$, then apply \eqref{eq:physical} to the resulting law. With finitely many deletions one can take the same sufficiently large precision constant for them all.

There is an equivalent entropy language for these cuts. For a diagonal probability state the cut entropy of its square-root amplitude is the reflected entropy of Dutta and Faulkner \cite[Eqs.~(1.1)--(1.3)]{df}. Indeed for a table $p$ the canonical purification across the doubled sides has coefficients $\sqrt{p(x,y)}$ on the orthonormal families indexed by $(x,x)$ and $(y,y)$.

The binary formula below recovers the classical case of the purification results of Negari and Baghali Khanian \cite[Theorem~1, Eqs.~(3)--(10) and Appendix~B, Proposition~1]{nbk}. They minimize over all purifications. To compare, copy each endpoint into a local auxiliary register on its own side of a separating cut. These isometries preserve the cut spectrum. Tracing out the copies and the intermediate legs now gives the diagonal state of the endpoint law. With one binary endpoint the matrix in \cite[Eq.~(B3)]{nbk} is just the two-row Gram matrix of $\sqrt p$, since the conditional states on the other side are diagonal. We include the short block argument for the deletion problem.

\begin{proposition}[One binary endpoint]\label{prop:binary}
Let $p$ be the joint law of the endpoints. If either endpoint is binary, then
\begin{equation}\label{eq:delete}
 \min_{P'\ \mathrm{obtained\ by\ deletion}}s(P')
 =s(p)= h_2(\op{\sqrt p}^{\,2}).
\end{equation}
In fact every finite law with the same endpoint marginal has cut minimum at least $s(p)$.
\end{proposition}

\begin{proof}
On every separating cut of the square-root amplitude, the Frobenius norms of the endpoint blocks are $\sqrt{p(x,y)}$. Thus \eqref{eq:block} bounds the largest squared singular value by $\lambda=\op{\sqrt p}^2$. The endpoint matrix has rank at most two and unit squared norm, so its squared spectrum is $(\lambda,1-\lambda)$, with $\lambda\ge1/2$. Padded with zeros, this list majorizes the squared spectrum of each cut. Indeed the first partial sum dominates and the second already equals one. Concavity of entropy under doubly stochastic averaging gives the lower bound. Deleting all interior observations attains it.
\end{proof}

In particular finite stochastic processing of the interior that preserves the joint endpoint law cannot lower the minimum below \eqref{eq:delete}. For fair signs of correlation $c$, the joint table has diagonal entries $(1+c)/4$ and off-diagonal entries $(1-c)/4$. Its entrywise square root has determinant $c/2$, so the squared singular values are $(1\pm\sqrt{1-c^2})/2$. This is the spectrum in the stronger additivity result of Polloreno and Smith \cite[Proposition~9, Eq.~(42)]{ps}, with crossover probability $(1-|c|)/2$ after a possible sign change. The rate after deleting the interior is $f(|c|)$ as in the introduction. This is strictly increasing on $[0,1]$.

\paragraph{Agreement of specified signs.}
The smallest disagreement probability after choosing a deterministic sign is $(1-|c|)/2$. It obeys
\begin{equation}\label{eq:agree}
 \frac{1-|c|}{2}
 \le\frac{\ln 2}{\sqrt 2}\big(\sqrt 2-f(|c|)\big).
\end{equation}
Indeed $1-h_2((1+u)/2)\ge u^2/(2\ln 2)$ for $0\le u\le1$, by comparing second derivatives and the value and slope at zero. Use $u=\sqrt{1-c^2}$ and $1-|c|\le 1-c^2$. Given any sequence of fair signs on one probability space, choose their signs recursively to minimize disagreement on each adjacent pair. On any finite interval the probability of a disagreement is bounded by the sum of the right sides of \eqref{eq:agree} over its edges. If these deficits are summable, the adjusted signs agree eventually almost surely by the first Borel--Cantelli lemma. This uses the rates for the specified pairs.

\subsection{A binary Markov chain}

\begin{proposition}\label{prop:chain}
For the law $P$ of a binary Markov chain $X_0,\ldots,X_m$, $m\ge1$, with the two ends distinguished,
\[
 s(P)=\min_{0\le i<m}H\big((\sigma_j(\sqrt{P_{i,i+1}})^2)_j\big),
\]
where $P_{i,i+1}$ is the joint law of consecutive sites.
\end{proposition}

\begin{proof}
The cut between the two intervals ending at $i$ and starting at $i+1$ has the same nonzero singular values as $\sqrt{P_{i,i+1}}$. In fact append the conditional past to $X_i$ and the conditional future to $X_{i+1}$ by their square-root probabilities. These maps are isometries since the conditioning site is retained. Conditional independence gives the desired amplitude. On null conditioning values any normalized conditional vector suffices.

Conversely, any separating cut puts the sites of some consecutive pair on opposite sides. Treat this pair as the two endpoints. Proposition~\ref{prop:binary} bounds the entropy at that cut below by the entropy of the pair amplitude. Minimizing over the possible pairs proves the reverse inequality.
\end{proof}

For the homogeneous free Ising chain the first spin is fair and the transition probability from $a$ to $b$ in $\{-1,1\}$ is $(1+cab)/2$, where $c=\tanh(\beta J)$. Indeed each row of the Boltzmann weights $\exp(\beta Jab)$ has the same sum. Consecutive spins have correlation $c$, and iterating the conditional mean $ca$ gives endpoint correlation $c^m$. Propositions~\ref{prop:chain} and~\ref{prop:binary} give the two rates in the introduction by Theorem~\ref{thm:minimum}.

\subsection{A three-state obstruction}

The following obstruction is the classical counterexample of Hayden, Lemm and Sorce \cite[\S2, Eq.~(2.1)]{hls} translated into the crossing problem.

\begin{proposition}[Hayden--Lemm--Sorce example]\label{prop:three}
There is a law $P$ on two three-state endpoints and one intermediate bit with $s(P)<s(p)$ for its endpoint marginal $p$.
\end{proposition}

\begin{proof}
Order the rows of \cite[Eq.~(2.1)]{hls} as $0,2,1$, keep the column order $0,1,2$ and take $t=\beta^{-1/2}$ in their parameter. Numbering the resulting rows and columns from one, we have
\[
 \sqrt p=\frac{1}{\sqrt{4+2t^2}}
 \begin{pmatrix}
 1&0&t\\
 1&1&0\\
 0&1&t
 \end{pmatrix}.
\]
The bit is one only at $(3,3)$. On the cut separating the row from the column and bit, the last column splits into $t e_1$ and $t e_3$ before normalization.

At $t=0$ the unnormalized row Gram matrix has eigenvalues $3,1,0$ and unit null vector $v=(1,-1,1)^\top/\sqrt 3$. Its perturbation is $t^2 Q$, with $Q=(e_1+e_3)(e_1+e_3)^\top$ for the endpoints and $Q=e_1e_1^\top+e_3e_3^\top$ for the split. The simple eigenvalue at zero has first derivative $v^\top Qv$ in $t^2$, by differentiating the eigenvalue equation and multiplying by $v^\top$. The two derivatives are $4/3$ and $2/3$. Dividing by $4+2t^2$, the smallest eigenvalues are respectively $t^2/3+O(t^4)$ and $t^2/6+O(t^4)$. The other two simple eigenvalues stay away from zero and their entropy terms change by $O(t^2)$. Hence the endpoint entropy exceeds the split entropy by
\[
 \frac{t^2}{6}\log(1/t^2)+O(t^2)>0
\]
for all sufficiently small positive $t$. The full minimum is at most the split entropy.
\end{proof}

\section{Discussion}

The flat converse is where arithmetic tensor geometry enters the lower bounds. The integer reductions control the effect of an arbitrary divisible correction even when the raw score has large norm. With a bound on total branch norm and no correction, Proposition~\ref{prop:ordinary} gives a separate estimate using only the endpoints.

The Markov example isolates two different questions. To price an entire path one must account for the dependence at every possible separating cut. To test what reaches a specified binary endpoint one can first sum out the interior. The second procedure makes \eqref{eq:agree} available for an actual sequence of observations. Proposition~\ref{prop:three} shows why the same minimization rule cannot be assumed for larger alphabets. All rates here concern representation of the indicated arrays. They give no bound on sampling time.

\end{document}